\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{The Fundamental Theorem of Finite Abelian Groups in Lean~4: Elementary Divisors, Invariant Factors, and Partition Classification}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{FiniteAbelian.lean}, namespace \texttt{FiniteAbelian}, 4{,}698 lines, 225{,}346 bytes) proving the Fundamental Theorem of Finite Abelian Groups together with its invariant-factor formulation, partition-bijection classification for $p$-groups, and coprime multiplicativity of isomorphism-class counts. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~equivalences, the finite pigeonhole principle, and classical cardinality \texttt{ncard} over arbitrary finite types; (ii)~primes, the Bezout identity, and prime-power factorizations; (iii)~additive abelian groups, subgroups, quotients, internal direct sums, Lagrange's theorem, element orders, and Cauchy's theorem; (iv)~cyclic groups $\mathbb{Z}/m\mathbb{Z}$, the Chinese Remainder Theorem, finite products \texttt{ProdZMod}, and exact $p^k$-torsion counting; (v)~coprime splitting and primary decomposition $G \cong \prod_p G[p^\infty]$; (vi)~the structure theorem for finite abelian $p$-groups via maximal-order cyclic direct-summand splitting; (vii)~elementary-divisor uniqueness via two-step finite-difference inversion of $\sum_i \min(e_i, k)$ from $|G[p^k]|$; (viii)~the full Fundamental Theorem of Finite Abelian Groups (existence and uniqueness up to permutation); (ix)~existence and uniqueness of the invariant-factor divisibility chain $d_1 \mid d_2 \mid \cdots \mid d_r$ with $d_i \ge 2$ via $p$-adic valuations and iterated CRT bundling; and (x)~an explicit bijection $\mathrm{AbIsoClass}(p^k) \simeq \mathrm{Partition}(k)$, coprime multiplicativity $\mathrm{AbIsoClass}(mn) \simeq \mathrm{AbIsoClass}(m) \times \mathrm{AbIsoClass}(n)$, and concrete counts for orders $p$, $p^2$, $p^3$, $p^4$, $12$, and $36$. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; and 1 using \texttt{Classical.choice}).
\end{abstract}

\noindent\textbf{MSC2020:} 20K01, 20D15.\\
\textbf{Keywords:} finite abelian groups, fundamental theorem, elementary divisors, invariant factors, $p$-groups, integer partitions, Chinese Remainder Theorem, Lean~4 formalization.

\section{Introduction}
The classification of finite abelian groups---every finite abelian group decomposes uniquely (up to permutation) into a finite direct product of cyclic groups of prime-power order, or equivalently uniquely as $\mathbb{Z}/d_1\mathbb{Z} \times \cdots \times \mathbb{Z}/d_r\mathbb{Z}$ with $2 \le d_1 \mid d_2 \mid \cdots \mid d_r$---is a cornerstone of algebra \cite{dummitfoote2004,hungerford1974,rotman1995}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{FiniteAbelian.lean}, namespace \texttt{FiniteAbelian}). Every definition, algebraic identity, cardinality calculation, structure theorem, uniqueness argument, and counting corollary is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. Building everything from scratch requires proving elementary foundations (equivalences, finite cardinality, Bezout's identity, quotient groups, Lagrange's and Cauchy's theorems) before ascending to primary decomposition, the maximal-order splitting lemma for $p$-groups, torsion-count uniqueness, invariant factors, and the partition bijection. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Finite Cardinality and Elementary Number Theory}
\label{sec:foundations}

\subsection{Equivalences, Pigeonhole, and \texttt{ncard}}
We define universe-polymorphic bijections \texttt{Equiv} $\alpha\;\beta$ as pairs of mutual inverses (\texttt{toFun}, \texttt{invFun}, \texttt{left\_inv}, \texttt{right\_inv}) equipped with \texttt{refl}, \texttt{symm}, \texttt{trans}, \texttt{prodCongr}, and classical construction \texttt{ofBijective}. The finite pigeonhole principle \texttt{not\_injective\_fin\_succ} states that for every $n \in \mathbb{N}$, no function $f : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ is injective. From it we derive \texttt{fin\_inj\_le}, \texttt{fin\_equiv\_eq} ($\mathrm{Fin}\,m \simeq \mathrm{Fin}\,n \Rightarrow m = n$), and \texttt{fin\_surj\_of\_inj}.

\begin{definition}[Finiteness and Cardinality]
A type $\alpha$ satisfies \texttt{Finite} $\alpha$ if there exists $n \in \mathbb{N}$ such that $\mathrm{Nonempty}(\mathrm{Equiv}\;\alpha\;(\mathrm{Fin}\,n))$. Using \texttt{Classical.choose}, we define \texttt{ncard} $\alpha : \mathbb{N}$ as this uniquely determined size and \texttt{finEquiv} $\alpha : \mathrm{Equiv}\;\alpha\;(\mathrm{Fin}\,(\mathrm{ncard}\,\alpha))$.
\end{definition}

Key cardinality results include \texttt{ncard\_fin}, \texttt{ncard\_punit}, the explicit row-major bijection \texttt{equivFinProd} : $\mathrm{Fin}\,m \times \mathrm{Fin}\,n \simeq \mathrm{Fin}(m \cdot n)$, multiplicativity \texttt{ncard\_prod} ($\mathrm{ncard}(\alpha \times \beta) = \mathrm{ncard}\,\alpha \cdot \mathrm{ncard}\,\beta$), duplicate-free list enumerations \texttt{finListEnum} and \texttt{equivListFin}, subtype finiteness and exact filter counts (\texttt{finite\_subtype}, \texttt{ncard\_subtype\_eq\_filter}, \texttt{ncard\_subtype\_le}, \texttt{ncard\_subtype\_lt}), \texttt{equiv\_of\_inj\_card\_eq} (an injection between finite types of equal cardinality is an equivalence), \texttt{exists\_max\_of\_nonempty} (used to select an element of maximal order in a finite $p$-group), and the well-ordering lemma \texttt{exists\_min\_nat}.

\subsection{Primes, Bezout Identity, and Prime-Power Factorizations}
We define \texttt{IsPrime} $p :\iff 2 \le p \land \forall d,\; d \mid p \to d = 1 \lor d = p$. We prove Euclid's lemma (\texttt{IsPrime.dvd\_mul}), prime divisibility of powers (\texttt{IsPrime.dvd\_pow}), coprimality of distinct prime powers (\texttt{IsPrime.pow\_coprime\_of\_ne}), concrete witnesses \texttt{isPrime\_two} and \texttt{isPrime\_three}, existence of prime factors (\texttt{exists\_prime\_factor}), the integer Bezout identity (\texttt{exists\_bezout} and \texttt{coprime\_bezout}), coprimality with products (\texttt{coprime\_prod\_right}), prime-power factor splitting (\texttt{pow\_factor\_split}), injectivity of prime powers (\texttt{prime\_pow\_inj}), and divisor classification for prime powers (\texttt{dvd\_pow\_eq}).

\section{Abelian Groups, Subgroups, Quotients, Lagrange, and Cauchy}
\label{sec:groups}

We model additive abelian groups as a typeclass \texttt{AddAbelianGroup} $G$ providing \texttt{zero}, \texttt{add}, \texttt{neg}, associativity, left identity, commutativity, and left inverse. Under namespace \texttt{AbG} we establish subtraction, natural scalar multiplication \texttt{nsmul}, integer scalar multiplication \texttt{zsmul}, and their full module-law suites (\texttt{nsmul\_add}, \texttt{add\_nsmul}, \texttt{mul\_nsmul}, \texttt{zsmul\_neg\_left}, \texttt{add\_zsmul}, \texttt{mul\_zsmul}).

Morphisms (\texttt{AddHom}), isomorphisms (\texttt{AddEquiv}), and the propositional isomorphism relation (\texttt{AddIso}) support direct products and preserve zero, negation, \texttt{nsmul}, \texttt{zsmul}, and \texttt{ncard}. A \texttt{Subgroup} $H$ carries a predicate $H.\mathrm{carrier} : G \to \mathrm{Prop}$ closed under $0$, $+$, and $-$, inducing an \texttt{AddAbelianGroup} on its subtype $H.\mathrm{Elem}$. We define \texttt{bot}, \texttt{top}, \texttt{sup} ($H + K$), and cyclic subgroups \texttt{zpowers} $a$. When $H \cap K = \{0\}$ and $H + K = G$, \texttt{Subgroup.internalDirectSumEquiv} constructs the explicit isomorphism $H \times K \xrightarrow{\sim} G$.

Quotient groups \texttt{QuotientGroup} $G\;H$ are built as quotients modulo $a \sim b \iff a - b \in H$. Using classical coset representatives \texttt{rep}, \texttt{QuotientGroup.splitEquiv} establishes a set-level bijection
\[
G \simeq H.\mathrm{Elem} \times \mathrm{QuotientGroup}\,G\;H,
\]
yielding immediately:

\begin{theorem}[Lagrange's Theorem and Cauchy's Theorem]
For every finite additive abelian group $G$ and subgroup $H$:
\begin{enumerate}
\item (\texttt{lagrange\_card}) $\mathrm{ncard}\,G = \mathrm{ncard}\,H.\mathrm{Elem} \cdot \mathrm{ncard}\,(\mathrm{QuotientGroup}\,G\;H)$.
\item (\texttt{order\_dvd\_card}, \texttt{card\_nsmul\_eq\_zero}) For every $x \in G$, $\mathrm{order}(x) \mid \mathrm{ncard}\,G$ and $(\mathrm{ncard}\,G) \cdot x = 0$.
\item (\texttt{cauchy}) If $p$ is prime and $p \mid \mathrm{ncard}\,G$, then there exists $x \in G$ with $\mathrm{order}(x) = p$.
\end{enumerate}
\end{theorem}

The proof of \texttt{cauchy} proceeds by strong induction on $n = \mathrm{ncard}\,G$: pick any nonzero $a \in G$; if $p \mid \mathrm{order}(a)$, then $(\mathrm{order}(a)/p) \cdot a$ has order~$p$; otherwise apply the inductive hypothesis to $G / \langle a \rangle$, whose order $n / \mathrm{order}(a) < n$ is still divisible by~$p$, lift a coset of order~$p$ to $x \in G$ with $p x \in \langle a \rangle$, and take $\mathrm{order}(a) \cdot x$ (which has order~$p$ since $\gcd(p, \mathrm{order}(a)) = 1$). We also deduce \texttt{order\_eq\_pow\_of\_card\_pow}: in a group of order $p^k$, every element has order $p^j$ for some $j \le k$.

\section{Cyclic Groups, CRT, and Torsion Counting}
\label{sec:cyclic}

For each $m > 0$, we define the cyclic group structure \texttt{zmodGroup} $m\;hm$ on $\mathrm{Fin}\,m$ under modular addition. For a list of positive moduli $ms : \mathrm{List}\,\mathbb{N}$, \texttt{ProdZMod} $ms$ is defined recursively as the iterated Cartesian product ending in \texttt{PUnit}, equipped with \texttt{prodZModGroup}, \texttt{prodZModFinite}, \texttt{ncard\_prodZMod} ($\mathrm{ncard}(\mathrm{ProdZMod}\,ms) = ms.\mathrm{prod}$), append equivalence \texttt{prodZModAppendEquiv}, and permutation invariance \texttt{prodZMod\_perm\_iso}.

\begin{theorem}[Chinese Remainder Theorem, \texttt{crtEquiv}]
For positive integers $a, b$ with $\gcd(a, b) = 1$, the map $x \mapsto (x \bmod a, x \bmod b)$ induces an additive group isomorphism
\[
\mathbb{Z}/(ab)\mathbb{Z} \xrightarrow{\;\sim\;} \mathbb{Z}/a\mathbb{Z} \times \mathbb{Z}/b\mathbb{Z}.
\]
\end{theorem}

Injectivity follows from divisibility by both coprime moduli $a$ and $b$, and surjectivity follows from equal cardinality ($ab = a \cdot b$) via \texttt{equiv\_of\_inj\_card\_eq} (wrapped into \texttt{AddEquiv.ofBijective}).

For any $t \in \mathbb{N}$, we define the $t$-torsion subgroup \texttt{torsion} $G\;t = \{ x \in G \mid t \cdot x = 0 \}$. It commutes with isomorphisms (\texttt{ncard\_torsion\_equiv}) and direct products (\texttt{ncard\_torsion\_prod}). By analyzing the equation $t \cdot x \equiv 0 \pmod m$ via $g = \gcd(m, t)$ and explicit indexing by multiples of $m/g$, we prove \texttt{ncard\_torsion\_zmod}:
\[
\mathrm{ncard}((\mathrm{torsion}\,(\mathbb{Z}/m\mathbb{Z})\;t).\mathrm{Elem}) = \gcd(m, t) \qquad (m, t > 0).
\]
In particular, for primes $p, q$ and exponents $e, k \in \mathbb{N}$:
\begin{align*}
|(\mathbb{Z}/p^e\mathbb{Z})[p^k]| &= p^{\min(e, k)} && (\text{\texttt{ncard\_torsion\_prime\_pow\_self}}), \\
|(\mathbb{Z}/q^e\mathbb{Z})[p^k]| &= 1 \quad (q \ne p) && (\text{\texttt{ncard\_torsion\_prime\_pow\_ne}}).
\end{align*}

\section{Coprime Splitting and Primary Decomposition}
\label{sec:primary}

\begin{theorem}[Coprime Splitting, \texttt{coprime\_split}]
Let $G$ be a finite abelian group with $|G| = a b$ and $\gcd(a, b) = 1$. Then there is an isomorphism
\[
G[a] \times G[b] \xrightarrow{\;\sim\;} G
\]
with $|G[a]| = a$ and $|G[b]| = b$.
\end{theorem}

Using Bezout coefficients $u a + v b = 1$, every $g \in G$ decomposes as $g = (v b) g + (u a) g$ with $(v b) g \in G[a]$ and $(u a) g \in G[b]$ (since $a b \cdot g = 0$ by \texttt{card\_nsmul\_eq\_zero}); similarly, $x \in G[a] \cap G[b]$ implies $x = (u a + v b) x = 0$. The cardinality identities $|G[a]| = a$ and $|G[b]| = b$ follow because no prime factor of $a$ divides $|G[b]|$ (by Cauchy's theorem) and vice versa, combined with $|G[a]| \cdot |G[b]| = a b$.

We define \texttt{exists\_primePowerFactors} to factor any $n > 0$ into a list of pairs $(p_i, e_i)$ with distinct primes $p_i$, exponents $e_i > 0$, and $\prod_i p_i^{e_i} = n$. Defining the $p$-primary component \texttt{pPrimary} $G\;p = \{ x \in G \mid \exists k,\; p^k \cdot x = 0 \}$ and proving \texttt{pPrimary\_eq\_torsion} ($G[p^\infty] = G[p^e]$ when $p^e \parallel |G|$), induction on the list of prime-power factors yields:

\begin{theorem}[Primary Decomposition, \texttt{primary\_decomposition}]
Every finite abelian group $G$ admits a factorization $\mathrm{ncard}\,G = \prod_{i} p_i^{e_i}$ into powers of distinct primes $p_i$ with $e_i > 0$ such that
\[
G \;\cong\; \prod_i G[p_i^\infty] \qquad (\text{\normalfont\texttt{ProdSubgroup}}\;G\;pf).
\]
\end{theorem}

\section{Structure Theorem for Finite Abelian $p$-Groups}
\label{sec:pgroup}

We first verify that every cyclic subgroup $\langle a \rangle$ is isomorphic to $\mathbb{Z}/\mathrm{order}(a)\mathbb{Z}$ (\texttt{zpowers\_equiv\_zmod}). The heart of the existence proof is the classical direct-summand splitting lemma for an element of maximal order:

\begin{lemma}[Maximal-Order Cyclic Complement, \texttt{exists\_complement\_zpowers\_max\_order}]
Let $G$ be a finite abelian group, $p$ a prime, $k > 0$, and $a \in G$ an element of order $p^k$ such that $p^k \cdot x = 0$ for all $x \in G$. Then there exists a subgroup $K \le G$ such that $\langle a \rangle \cap K = \{0\}$ and $\langle a \rangle + K = G$.
\end{lemma}

The proof proceeds by strong induction on $d = |G| - |K|$ among subgroups $K$ disjoint from $H = \langle a \rangle$. If $H + K \ne G$, we pick $z \notin H + K$ and let $p^j$ ($j \ge 1$) be the order of the coset $z + (H + K)$ in $G / (H + K)$; setting $y = p^{j-1} z$ gives $y \notin H + K$ with $p y \in H + K$. Writing $p y = c a + k_0$ ($c \in \mathbb{Z}$, $k_0 \in K$) and multiplying by $p^{k-1}$ yields $p^{k-1} c a = -p^{k-1} k_0 \in H \cap K = \{0\}$ (using $p^k y = 0$). Since $\mathrm{order}(a) = p^k$, this forces $p \mid c$; writing $c = p c'$ and setting $y' = y - c' a$ gives $y' \notin H + K$ (hence $y' \notin K$) with $p y' = k_0 \in K$. The enlarged subgroup $K' = K + \langle y' \rangle$ has strictly larger cardinality (so $|G| - |K'| < d$) and remains disjoint from $H$: if $h = k_1 + t y' \in H \cap K'$ with $p \nmid t$, choosing Bezout coefficients gives $y' \in H + K$, a contradiction; if $p \mid t$, then $t y' \in K$, reducing to $H \cap K = \{0\}$. Applying the inductive hypothesis to $K'$ yields the desired complement.

By strong induction on the exponent $n$, combining \texttt{exists\_max\_of\_nonempty}, \texttt{exists\_complement\_zpowers\_max\_order}, and sorting/insertion into descending order (\texttt{SortedDesc}), we establish:

\begin{theorem}[Structure Theorem for $p$-Groups, \texttt{pgroup\_structure}]
Let $p$ be a prime, $n \in \mathbb{N}$, and $G$ a finite abelian group with $|G| = p^n$. Then there exists a descending list of positive integers $es$ (\texttt{SortedDesc} $es$, $\forall e \in es,\; 0 < e$) with $es.\mathrm{sum} = n$ such that
\[
G \;\cong\; \prod_{e \in es} \mathbb{Z}/p^e\mathbb{Z}.
\]
\end{theorem}

\section{Elementary-Divisor Uniqueness via Torsion Counting}
\label{sec:uniqueness}

Define \texttt{IsElemDivisors} $eds :\iff \forall (p, e) \in eds,\; \mathrm{IsPrime}\,p \land 0 < e$. By induction over $eds$, using \texttt{ncard\_torsion\_prod}, \texttt{ncard\_torsion\_prime\_pow\_self}, and \texttt{ncard\_torsion\_prime\_pow\_ne}, we compute the exact $p^k$-torsion size of any product of prime-power cyclic groups (\texttt{ncard\_torsion\_prodZMod\_eds}):
\[
\left|\left(\prod_{(q, e) \in eds} \mathbb{Z}/q^e\mathbb{Z}\right)[p^k]\right|
\;=\;
p^{\sum_{\substack{(q, e) \in eds \\ q = p}} \min(e, k)}.
\]

For any list of exponents $es$, define $\mathrm{countGe}\,es\,k = |\{ e \in es \mid k \le e \}|$. Two elementary list identities invert the truncated-sum function $S_{es}(k) = \sum_{e \in es} \min(e, k)$:
\begin{align*}
S_{es}(k+1) &= S_{es}(k) + \mathrm{countGe}\,es\,(k+1) && (\text{\texttt{sum\_min\_succ}}), \\
\mathrm{countGe}\,es\,k &= es.\mathrm{count}\,k + \mathrm{countGe}\,es\,(k+1) && (\text{\texttt{countGe\_eq\_count\_add}}).
\end{align*}
Consequently, \texttt{count\_eq\_of\_sum\_min\_eq} proves that two lists of positive exponents with identical $S(k)$ for all $k \in \mathbb{N}$ have identical multiplicities for every $k$. By \texttt{prime\_pow\_inj}, an isomorphism between two elementary-divisor products equates the truncated sums for every prime $p$ and every $k \in \mathbb{N}$, hence equates the multiplicity of every pair $(p, e)$. Applying \texttt{perm\_of\_count\_eq} yields:

\begin{theorem}[Elementary-Divisor Uniqueness, \texttt{elementary\_divisor\_uniqueness}]
If \texttt{IsElemDivisors} $eds_1$, \texttt{IsElemDivisors} $eds_2$, and
\[
\prod_{(p, e) \in eds_1} \mathbb{Z}/p^e\mathbb{Z}
\;\cong\;
\prod_{(p, e) \in eds_2} \mathbb{Z}/p^e\mathbb{Z},
\]
then $eds_1$ is a permutation of $eds_2$ ($eds_1.\mathrm{Perm}\;eds_2$).
\end{theorem}

\section{Fundamental Theorem of Finite Abelian Groups}
\label{sec:ftfag}

Combining primary decomposition (Theorem~\ref{sec:primary}) and the $p$-group structure theorem (Theorem~\ref{sec:pgroup}) via strong induction on $n = |G|$ yields \texttt{elementary\_divisor\_existence}. Pairing it immediately with \texttt{elementary\_divisor\_uniqueness} yields the centerpiece theorem:

\begin{theorem}[Fundamental Theorem of Finite Abelian Groups, \texttt{fundamental\_theorem\_finite\_abelian}]
For every finite additive abelian group $G$, there exists a list of prime-power pairs $eds : \mathrm{List}(\mathbb{N} \times \mathbb{N})$ satisfying \texttt{IsElemDivisors} $eds$ such that:
\begin{enumerate}
\item $\prod_{(p, e) \in eds} p^e = \mathrm{ncard}\,G$,
\item $G \cong \prod_{(p, e) \in eds} \mathbb{Z}/p^e\mathbb{Z}$, and
\item for every other list $eds'$ satisfying \texttt{IsElemDivisors} $eds'$ and $G \cong \prod_{(p, e) \in eds'} \mathbb{Z}/p^e\mathbb{Z}$, we have $eds'.\mathrm{Perm}\;eds$.
\end{enumerate}
\end{theorem}

\section{Invariant-Factor Formulation}
\label{sec:invariant}

Define \texttt{IsInvariantFactors} $ds :\iff (\forall d \in ds,\; 2 \le d) \land ds.\mathrm{Pairwise}\,(\cdot \mid \cdot)$. To translate cleanly between elementary divisors and invariant factors, we define the $p$-adic valuation \texttt{padicVal} $p\;n$ (returning $0$ when $p < 2$ or $n = 0$) and verify its standard algebraic properties: \texttt{padicVal\_eq\_zero\_of\_not\_dvd}, \texttt{padicVal\_one}, \texttt{padicVal\_mul\_prime}, \texttt{padicVal\_pow\_self}, \texttt{padicVal\_pow\_ne}, \texttt{padicVal\_mul}, \texttt{padicVal\_le\_of\_dvd}, \texttt{dvd\_of\_padicVal\_le}, and \texttt{eq\_of\_padicVal\_eq}. We also iterate \texttt{crtEquiv} into the multi-factor isomorphism \texttt{zmod\_prod\_coprime\_equiv}: for any pairwise-coprime list $ms$ of positive integers,
\[
\mathbb{Z}/(ms.\mathrm{prod})\mathbb{Z} \;\xrightarrow{\;\sim\;}\; \prod_{m \in ms} \mathbb{Z}/m\mathbb{Z}.
\]

\begin{theorem}[Invariant-Factor Existence and Uniqueness]
\begin{enumerate}
\item (\texttt{invariant\_factor\_existence}) Every finite abelian group $G$ admits a list $ds$ satisfying \texttt{IsInvariantFactors} $ds$ with $ds.\mathrm{prod} = \mathrm{ncard}\,G$ and $G \cong \mathrm{ProdZMod}\;ds$.
\item (\texttt{invariant\_factor\_uniqueness}) If \texttt{IsInvariantFactors} $ds_1$, \texttt{IsInvariantFactors} $ds_2$, and $\mathrm{ProdZMod}\;ds_1 \cong \mathrm{ProdZMod}\;ds_2$, then $ds_1 = ds_2$ (exact equality).
\end{enumerate}
\end{theorem}

For existence, we repeatedly peel off the product of the maximum prime power for each distinct prime present in $eds$, yielding a descending divisibility chain whose elements are all $\ge 2$; reversing produces $ds$ with $d_1 \mid d_2 \mid \cdots \mid d_r$, while \texttt{zmod\_prod\_coprime\_equiv} merges each peeled layer into a single cyclic factor. For uniqueness, we expand both $ds_1$ and $ds_2$ into elementary-divisor lists $eds_1, eds_2$ via CRT, deduce $eds_1.\mathrm{Perm}\;eds_2$ by \texttt{elementary\_divisor\_uniqueness}, and use \texttt{padicVal\_le\_of\_dvd} and \texttt{eq\_of\_padicVal\_eq} to show that the divisibility-chain condition uniquely forces each position's $p$-adic valuation (sorting the prime-power exponents monotonically), whence $ds_1 = ds_2$.

\section{Integer Partitions, Multiplicativity, and Witnesses}
\label{sec:partitions}

Define integer partitions of $k$ as descending lists of positive integers summing to $k$:
\[
\mathrm{IsPartition}\;k\;l :\iff (\forall x \in l,\; 0 < x) \land \mathrm{SortedDesc}\;l \land l.\mathrm{sum} = k.
\]
To avoid universe-level issues when quotienting isomorphism classes of finite abelian groups of order $n$, we bundle structures on the canonical carrier $\mathrm{Fin}\,n$ in \texttt{AbGroupOn} $n$, define the isomorphism setoid \texttt{isoSetoid} $n$, and set $\mathrm{AbIsoClass}\;n = \mathrm{Quotient}(\mathrm{isoSetoid}\;n)$ (living in \texttt{Type}). Using structure transport along equivalences (\texttt{transportGroup}, \texttt{transportAddEquiv}), we establish:

\begin{theorem}[Partition Bijection and Coprime Multiplicativity]
\begin{enumerate}
\item (\texttt{pgroup\_iso\_equiv\_partition}) For every prime $p$ and $k \in \mathbb{N}$, there is an explicit bijection
\[
\mathrm{AbIsoClass}(p^k) \;\simeq\; \{ l : \mathrm{List}\,\mathbb{N} \mid \mathrm{IsPartition}\;k\;l \}.
\]
\item (\texttt{iso\_class\_mul\_coprime}) For positive integers $m, n$ with $\gcd(m, n) = 1$, there is an explicit bijection
\[
\mathrm{AbIsoClass}(m n) \;\simeq\; \mathrm{AbIsoClass}(m) \times \mathrm{AbIsoClass}(n).
\]
\end{enumerate}
\end{theorem}

The forward map of \texttt{pgroup\_iso\_equiv\_partition} extracts the sorted exponent list from \texttt{pgroup\_structure}; well-definedness and left-invertibility follow from \texttt{elementary\_divisor\_uniqueness} and \texttt{eq\_of\_perm\_sortedDesc}, while the backward map realizes each partition $l$ as $\prod_{e \in l} \mathbb{Z}/p^e\mathbb{Z}$ transported to $\mathrm{Fin}(p^k)$. For \texttt{iso\_class\_mul\_coprime}, the forward map sends $[G]$ to $([G[m]], [G[n]])$ via \texttt{coprime\_split} and the backward map forms the direct product transported via \texttt{equivFinProd}. Note that handling the two distinct local group instances $g_A$ and $g_B$ on $\mathrm{Fin}(mn)$ inside the well-definedness proof of the forward map requires explicit instance annotation (\texttt{@AddEquiv.toFun \_ \_ gA gB eqv}, etc.) so Lean's typeclass synthesizer does not conflate them.

Finally, we explicitly classify partitions for $k = 1, 2, 3, 4$ (\texttt{partitions\_1}--\texttt{partitions\_4}) and obtain exact machine-checked counts:
\begin{itemize}
\item For every prime $p$: $|\mathrm{AbIsoClass}(p)| = 1$ (\texttt{count\_abelian\_p\_pow\_one}), $|\mathrm{AbIsoClass}(p^2)| = 2$ (\texttt{count\_abelian\_p\_sq}), $|\mathrm{AbIsoClass}(p^3)| = 3$ (\texttt{count\_abelian\_p\_cube}), and $|\mathrm{AbIsoClass}(p^4)| = 5$ (\texttt{count\_abelian\_p\_fourth}).
\item For composite orders: $|\mathrm{AbIsoClass}(12)| = 2$ (\texttt{count\_abelian\_12}) and $|\mathrm{AbIsoClass}(36)| = 4$ (\texttt{count\_abelian\_36}).
\end{itemize}

\section{Verification and Axiom Audit}
\label{sec:verification}

All definitions and theorems in \texttt{FiniteAbelian.lean} (4{,}698 lines, 225{,}346 bytes) were verified directly by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 29 depend on \texttt{[propext, Classical.choice, Quot.sound]}, and 1 (\texttt{Subgroup.internalDirectSumEquiv}) depends only on \texttt{[Classical.choice]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{not\_injective\_fin\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Product cardinality & \texttt{ncard\_prod} & \texttt{propext, Classical.choice, Quot.sound} \\
Inj.\ + equal card $\Rightarrow$ equiv & \texttt{equiv\_of\_inj\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime factor existence & \texttt{exists\_prime\_factor} & \texttt{propext, Classical.choice, Quot.sound} \\
Bezout identity & \texttt{coprime\_bezout} & \texttt{propext, Classical.choice, Quot.sound} \\
Internal direct sum & \texttt{Subgroup.internalDirectSumEquiv} & \texttt{Classical.choice} \\
Quotient splitting bijection & \texttt{QuotientGroup.splitEquiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange's theorem & \texttt{lagrange\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Element order divides $|G|$ & \texttt{order\_dvd\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
$|G| \cdot x = 0$ & \texttt{card\_nsmul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Cauchy's theorem & \texttt{cauchy} & \texttt{propext, Classical.choice, Quot.sound} \\
Chinese Remainder Theorem & \texttt{crtEquiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Cyclic torsion count & \texttt{ncard\_torsion\_zmod} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprime splitting & \texttt{coprime\_split} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime-power factorization & \texttt{exists\_primePowerFactors} & \texttt{propext, Classical.choice, Quot.sound} \\
Primary decomposition & \texttt{primary\_decomposition} & \texttt{propext, Classical.choice, Quot.sound} \\
Cyclic subgroup iso & \texttt{zpowers\_equiv\_zmod} & \texttt{propext, Classical.choice, Quot.sound} \\
Max-order complement & \texttt{exists\_complement\_zpowers\_max\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
$p$-group structure theorem & \texttt{pgroup\_structure} & \texttt{propext, Classical.choice, Quot.sound} \\
Truncated-sum inversion & \texttt{count\_eq\_of\_sum\_min\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Elementary-divisor torsion & \texttt{ncard\_torsion\_prodZMod\_eds} & \texttt{propext, Classical.choice, Quot.sound} \\
Elem.\ divisor uniqueness & \texttt{elementary\_divisor\_uniqueness} & \texttt{propext, Classical.choice, Quot.sound} \\
Elem.\ divisor existence & \texttt{elementary\_divisor\_existence} & \texttt{propext, Classical.choice, Quot.sound} \\
Fundamental Theorem & \texttt{fundamental\_theorem\_finite\_abelian} & \texttt{propext, Classical.choice, Quot.sound} \\
Invariant-factor existence & \texttt{invariant\_factor\_existence} & \texttt{propext, Classical.choice, Quot.sound} \\
Invariant-factor uniqueness & \texttt{invariant\_factor\_uniqueness} & \texttt{propext, Classical.choice, Quot.sound} \\
Partition bijection ($p^k$) & \texttt{pgroup\_iso\_equiv\_partition} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprime multiplicativity & \texttt{iso\_class\_mul\_coprime} & \texttt{propext, Classical.choice, Quot.sound} \\
Count for order $p^4$ & \texttt{count\_abelian\_p\_fourth} & \texttt{propext, Classical.choice, Quot.sound} \\
Count for order $36$ & \texttt{count\_abelian\_36} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{FiniteAbelian.lean} (namespace \texttt{FiniteAbelian}; verbatim transcript in \texttt{anc/verification.log}). Totals: 29 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[Classical.choice]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}